\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A conjecture of Erickson on sign patterns that require eventual exponential nonnegativity}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\QQ}{\mathcal Q}
\newcommand{\file}[1]{\texttt{#1}}

\title[Eventual exponential nonnegativity of sign patterns]{A conjecture of Erickson on sign patterns that require eventual exponential nonnegativity}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A real square matrix $A$ is eventually exponentially nonnegative if all entries of $e^{\tau A}$ are nonnegative for all
large $\tau$. A sign pattern requires this property if every real matrix with these signs has it. In 2015 Erickson
conjectured that this holds if and only if the signed digraph of the pattern satisfies three conditions. We prove that the
conditions are sufficient, which was known for triangular patterns. They are not necessary: the pattern with the rows
$(0,+,-)$, $(0,0,+)$, $(+,0,0)$ requires even eventual exponential positivity, and there are similar examples of every order
$n\ge3$. So a theorem of Ellison, Hogben and Tsatsomeros (2010) needs an additional assumption. The published proofs of
necessity do not cover cycles of length two with exactly one negative arc. We show that this is the only exception, and that
the conjecture and the theorem of 2010 are true for patterns without such cycles. We also list the patterns of order three
that require eventual exponential nonnegativity, and show that Erickson's bound for the number of negative entries holds for
all patterns.
\end{abstract}

\maketitle

\section{Introduction}

A real square matrix $A$ is \emph{eventually exponentially nonnegative} (EEN) if all entries of $e^{\tau A}$ are nonnegative for
all $\tau\ge\tau_0$ with some $\tau_0$, and \emph{eventually exponentially positive} (EEP) if all of them are positive for all
$\tau\ge\tau_0$ with some $\tau_0$. It is \emph{exponentially positive} if they are positive for all $\tau>0$. Such matrices belong to
linear systems $x'=Ax$ in which every solution with a nonnegative start is nonnegative after some time and stays so. A \emph{sign pattern} is a
square array $S=(S_{ij})$ of signs $+$, $-$ and $0$. Let $\QQ(S)$ be the set of all real matrices $A=(a_{ij})$ such that every
$a_{ij}$ has the sign $S_{ij}$. The pattern $S$ \emph{requires} a property if every matrix in $\QQ(S)$ has it.

\subsection{An example}\label{sec:example}

Theorem 2.9 of Ellison, Hogben and Tsatsomeros \cite{EHT} says that the following statements are equivalent for a square sign pattern
$S$: (1) $S$ requires eventual exponential positivity; (2) $S$ is irreducible and its off-diagonal entries are nonnegative; (3) $S$
requires exponential positivity. The statements (2) and (3) are equivalent and imply (1). But (1) does not imply (2). Let
$a,b,c,d>0$ and
\begin{equation}\label{eq:example}
  S=\begin{pmatrix}0&+&-\\0&0&+\\+&0&0\end{pmatrix},\qquad
  A=\begin{pmatrix}0&a&-c\\0&0&d\\b&0&0\end{pmatrix}\in\QQ(S).
\end{equation}
The characteristic polynomial of $A$ is $f(z)=z^3+bcz-abd$. It is strictly increasing on the real line, and $f(0)<0$. So it has
exactly one real zero $h$, this zero is simple, and $h>0$. The other two zeros are complex conjugates, and since the sum of all three
is $0$, their real part is $-h/2$. Because of $f(h)=0$ the vectors
\[
  x=(h^2,\,bd,\,bh)^T\qquad\text{and}\qquad y=(bh,\,ab,\,h^2)^T
\]
satisfy $Ax=hx$ and $y^TA=hy^T$, and all their entries are positive. Therefore $e^{-h\tau}e^{\tau A}$ tends to the positive matrix
$xy^T/(y^Tx)$ as $\tau\to\infty$, and $A$ is EEP. (This is the known criterion \cite[Proposition 1.6]{ACE}.) So $S$ requires eventual
exponential positivity, although it is irreducible and has a negative entry outside the diagonal. (If $a=b=c=d=1$, then $(A+I)^8$ and
$(A+I)^9$ are positive, hence also $(A+I)^k$ for all $k\ge56$. By \cite[Theorem 1.4]{EHT} this shows again that $A$ is EEP.)

The proof that (1) implies (2) in \cite{EHT} starts from a matrix $C$ that has entries $\pm1$ on a cycle through the negative
entry and zeros elsewhere, and it examines those eigenvalues of $C+\varepsilon B$, for $B\in\QQ(S)$ and small $\varepsilon>0$, that
come from the nonzero eigenvalues of $C$. If the cycle has length $2$ and exactly one negative entry, then the nonzero eigenvalues
of $C$ are $i$ and $-i$ with real part $0$, and the rightmost eigenvalue of $C+\varepsilon B$ can come from the eigenvalue $0$ of
$C$, as it does in the example.

For all other cycles the argument is complete, and Theorem 2.9 is true for all sign patterns of order at least $2$ in which no two
entries $S_{st}$ and $S_{ts}$ have opposite signs (Corollary~\ref{cor:eep}). The main results of \cite{EHT}, which characterize the
sign patterns that require eventual positivity and eventual nonnegativity \cite[Theorems 2.3 and 2.6]{EHT}, are not affected. They are
about the powers of a matrix. There the modulus of the eigenvalues matters and not the real part, and the same argument works for all cycles.

\subsection{The conjecture}

The \emph{signed digraph} $\Gamma(S)$ of a sign pattern $S$ of order $n$ has the vertices $1,\dots,n$ and an arc $(u,v)$ with the
sign $S_{uv}$ for every nonzero entry $S_{uv}$. The arcs $(u,u)$ are called loops. A \emph{walk} of length $m\ge0$ from $u$ to $v$
is a sequence $u=w_0,w_1,\dots,w_m=v$ of vertices such that all pairs $(w_{l-1},w_l)$ are arcs, and $w_1,\dots,w_{m-1}$ are its
\emph{interior vertices}. It is a \emph{path} if all its vertices are different. A \emph{cycle} of length $m\ge2$ is a walk with
$w_0=w_m$ such that $w_1,\dots,w_m$ are different. A walk, a path or a cycle is \emph{arc-positive} if all its arcs are positive. It
may pass through a vertex with a negative loop, as long as it does not use this loop. The pattern $S$ is irreducible if and only if
$\Gamma(S)$ is strongly connected, that is, if there are walks from every vertex to every other one.

\begin{conjecture}[Erickson {\cite[Conjecture 3.18]{E}}]\label{conj:erickson}
A sign pattern $S$ requires eventual exponential nonnegativity if and only if the following conditions hold.
\begin{enumerate}
\item[(i)] Every cycle of length at least $2$ in $\Gamma(S)$ is arc-positive.
\item[(ii)] A walk in $\Gamma(S)$ that contains a negative arc other than a loop contains neither a positive loop nor a cycle of
length at least $2$.
\item[(iii)] For every negative arc $(s,t)$ with $s\ne t$ there is an arc-positive walk from $s$ to $t$ with an interior vertex
that does not have a negative loop.
\end{enumerate}
\end{conjecture}

(In \cite{E} the cycle in (ii) is called arc-positive in parentheses, which makes no difference because of (i), and the words $s\ne t$ are not
written out in (iii).) Theorem 3.15 of \cite{E} says that the three conditions are necessary. Theorem 3.23 of \cite{E} says that they are
sufficient if $S$ is permutation similar to an upper triangular pattern, which means that $\Gamma(S)$ has no cycles of length at least $2$.
For all other patterns the sufficiency was open.

The pattern $T$ of order $3$ with $T_{12}=T_{23}=+$, $T_{13}=-$ and zeros elsewhere shows what the conditions mean. For a matrix with the
entries $a$, $d$ and $-c$ at these places the entry $(1,3)$ of $e^{\tau A}$ is $\frac12ad\tau^2-c\tau$, which is positive for large $\tau$. So $T$
requires eventual exponential nonnegativity \cite[Example 3.3]{E}. If the vertex $2$ on the walk $1,2,3$ has a negative loop, $a_{22}=-l$, then
the entry is at most $(ad/l-c)\tau$, and this is negative if $c>ad/l$. This is the reason for (iii). If instead the vertex $3$ has a positive
loop, $a_{33}=l$, then the entry is asymptotically equal to $(ad/l-c)e^{l\tau}/l$, which is again negative if $c>ad/l$. This is the reason for
(ii). The pattern $S$ in \eqref{eq:example} arises from $T$ by one more positive arc, from $3$ to $1$. It closes the cycles $1,3,1$ and
$1,2,3,1$, and so $S$ satisfies neither (i) nor (ii).

\subsection{Results}

\begin{theorem}\label{thm:sufficient}
If a sign pattern satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)}, then it requires eventual exponential nonnegativity.
\end{theorem}

\begin{theorem}\label{thm:examples}
Let $n\ge3$, and let $S$ be the sign pattern of order $n$ with the positive entries $(1,2),(2,3),\dots,(n-1,n),(n,1)$, the negative
entry $(1,n)$ and zeros elsewhere. Then $S$ requires eventual exponential positivity, but it satisfies neither \textup{(i)} nor
\textup{(ii)}.
\end{theorem}

A larger family of such patterns is described in Theorem~\ref{thm:family}. We say that two vertices $s$ and $t$ are a \emph{mixed pair}
of $S$ if one of the entries $S_{st}$ and $S_{ts}$ is positive and the other one is negative. So a mixed pair is a cycle of length $2$ with
exactly one negative arc.

\begin{theorem}\label{thm:necessary}
Let $S$ be a sign pattern that requires eventual exponential nonnegativity. Then \textup{(iii)} holds, and \textup{(i)} and
\textup{(ii)} hold in the following form.
\begin{enumerate}
\item[\textup{(i$'$)}] Every cycle of length at least $2$ in $\Gamma(S)$ is arc-positive or is a mixed pair.
\item[\textup{(ii$'$)}] A walk in $\Gamma(S)$ that contains a negative arc which is neither a loop nor an arc of a mixed pair
contains neither a positive loop nor a cycle of length at least $2$.
\end{enumerate}
\end{theorem}

Without mixed pairs this is the same as (i) and (ii), and a pattern with a mixed pair does not satisfy (i). Together with
Theorem~\ref{thm:sufficient} this gives the following result.

\begin{corollary}\label{cor:conjecture}
A sign pattern satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)} if and only if it has no mixed pair and requires eventual
exponential nonnegativity. In particular, Conjecture~\ref{conj:erickson} is true for all sign patterns without mixed pairs.
\end{corollary}

\begin{corollary}\label{cor:eep}
Let $S$ be a sign pattern of order $n\ge2$ without mixed pairs. Then the statements \textup{(1)}, \textup{(2)} and \textup{(3)} in
Section~\textup{\ref{sec:example}} are equivalent to each other and to \textup{(4)}: $S$ is irreducible and requires eventual exponential
nonnegativity.
\end{corollary}

\begin{theorem}\label{thm:small}
Conjecture~\ref{conj:erickson} is true for all sign patterns of order at most $2$. A sign pattern of order $3$ requires eventual exponential
nonnegativity if and only if it satisfies \textup{(i)}, \textup{(ii)} and \textup{(iii)} or arises by a permutation of the indices from one
of the ten patterns
\begin{equation}\label{eq:ten}
  \begin{pmatrix}\lambda_1&+&-\\0&\lambda_2&+\\+&0&\lambda_3\end{pmatrix}\ \ \bigl(\lambda_1,\lambda_3\in\{0,-\},\
  \lambda_2\in\{0,+\}\bigr),\qquad
  \begin{pmatrix}0&+&0\\-&\lambda&+\\+&-&0\end{pmatrix}\ \ \bigl(\lambda\in\{0,-\}\bigr).
\end{equation}
These ten patterns require even eventual exponential positivity.
\end{theorem}

Thus $1836$ of the $19683$ sign patterns of order $3$ require eventual exponential nonnegativity: $1728$ without a negative entry
outside the diagonal, $48$ others that satisfy (i), (ii) and (iii), and $60$ that arise from \eqref{eq:ten}.

\subsection{Earlier statements and related work}\label{sec:related}

The proof of Proposition 3.9 in \cite{E} does not cover mixed pairs either. The statements in \cite{E} that need the additional assumption that
there is no mixed pair are Theorem 1.5, which is quoted from \cite{EHT}, Proposition 3.9 and the remark after it, Proposition 3.10, Corollaries 3.11 and 3.17, and parts (i) and
(ii) of Theorem 3.15. With this assumption they are true. Proposition 3.12, Lemmas 3.13 and 3.14 and part (iii) of Theorem 3.15 are true for all
sign patterns by Theorem~\ref{thm:necessary}, and so is the bound $\frac{(n-1)(n-2)}2+2$ for the number of negative entries of a sign pattern of order
$n$ that requires eventual exponential nonnegativity \cite[Theorem 3.25 and Corollary 3.26]{E}, see Proposition~\ref{prop:count}. We have not found a
correction of these statements in the literature, and the dissertation \cite{ED} has them in the same form. Yu, Huang and Xu \cite{YHX} and Yu, Li,
Mou and Xu \cite{YLMX} apply Theorem 2.9 of \cite{EHT} to patterns whose graphs are trees. This is not affected: they only need that (2) implies (1),
and by Lemma~\ref{lem:necessary}(d) the whole theorem is true for such patterns.

For a weaker property our examples were known. A real square matrix $A$ is called algebraically positive if all entries of $p(A)$ are
positive for some real polynomial $p$. Kirkland, Qiao and Zhan \cite{KQZ} showed that this is the case if and only if $A$ has a simple real
eigenvalue with positive right and left eigenvectors. The pattern $S$ in \eqref{eq:example} is on the list by Abagat and Pelejo \cite{AP} of the
irreducible patterns of order $3$ that require algebraic positivity, and the patterns in Theorem~\ref{thm:examples} are among those of Das
\cite[Theorem 3.15]{D}. These papers do not treat the matrix exponential, for which the eigenvalue has to be the rightmost one. This is not
automatic. The pattern of order $5$ with the positive entries $(1,2),(2,3),(3,4),(4,5),(5,1)$, the negative entries $(2,1),(4,3)$ and zeros
elsewhere requires algebraic positivity by \cite[Theorem 3.15]{D}. But if $a_{21}=-9$, $a_{43}=-10$ and the other five entries are $1$, then the
characteristic polynomial is $z^5+19z^3+90z-1$. Rounded to two decimals its zeros are $0.01$, $0.04\pm3.17i$ and $-0.05\pm2.99i$. So the rightmost
eigenvalues are not real, and this pattern does not require eventual exponential nonnegativity.

\section{Tools}\label{sec:tools}

For $A\in\QQ(S)$ the entry $(i,j)$ of $A^k$ is the sum of the products $a_{w_0w_1}a_{w_1w_2}\cdots a_{w_{k-1}w_k}$ over all walks of
length $k$ from $i$ to $j$ in $\Gamma(S)$. So the entry $(i,j)$ of $e^{\tau A}$ depends only on the walks from $i$ to $j$. If there are
none, it is $0$ for all $\tau$. Otherwise $(e^{\tau A})_{ij}=(e^{\tau A[H]})_{ij}$, where $H$ is any set that contains all vertices of
these walks, and $A[H]$ is the principal submatrix with the rows and columns in $H$. Two vertices belong to the same \emph{strong
component} of a digraph if there are walks from each of them to the other one. If $C$ is a strong component of $\Gamma(S)$, then all walks
between vertices of $C$ stay in $C$. So if $S$ requires eventual exponential nonnegativity, then the pattern $S[C]$ does so, too.
Moreover, $S$ requires eventual exponential nonnegativity if and only if the transposed pattern $S^T$ does, and $\Gamma(S^T)$ arises from
$\Gamma(S)$ by reversing all arcs. In this sense we shall argue by symmetry.

\begin{lemma}\label{lem:pole}
Let $A$ be a real square matrix, $E(\tau)=(e^{\tau A})_{ij}$ and $R(z)=((zI-A)^{-1})_{ij}$. Let $r$ be a real number such that all
poles of the rational function $R$ other than $r$ have real part less than $r$. If $R(z)\to+\infty$ as $z$ decreases to $r$, then
$E(\tau)>0$ for all large $\tau$. If $R(z)\to-\infty$, then $E(\tau)<0$ for all large $\tau$.
\end{lemma}

\begin{proof}
The function $R$ is the Laplace transform of $E$ and vanishes at infinity. So it is a sum of terms $c_{\lambda,m}(z-\lambda)^{-m}$,
and $E(\tau)$ is the sum of the corresponding terms $c_{\lambda,m}\tau^{m-1}e^{\lambda\tau}/(m-1)!$. In both cases $r$ is a pole. If $M$
is its order, then $c_{r,M}$ has the sign of $R(z)$ for real $z>r$ close to $r$, and for large $\tau$ the term with $\lambda=r$ and
$m=M$ dominates all others.
\end{proof}

A real square matrix $P=(p_{uv})$ is called essentially nonnegative if $p_{uv}\ge0$ for all $u\ne v$. Then $P+cI\ge0$ (entry by entry) for
some $c>0$. By the theorem of Perron and Frobenius the largest real part $r(P)$ of an eigenvalue of $P$ is itself an eigenvalue, and
$r(P)+c$ is the spectral radius of $P+cI$. In particular, $r(P)\ge p_{uu}$ for all $u$. Now let the digraph of $P$, which has an arc for
every nonzero entry, be strongly connected. This includes the case of a single vertex. Then $r(P)$ is a simple eigenvalue with positive right
and left eigenvectors, and all other eigenvalues have smaller real part. Hence
\begin{equation}\label{eq:infinite}
  \bigl((zI-P)^{-1}\bigr)_{uu}\to+\infty\quad\text{as $z$ decreases to $r(P)$, for every $u$.}
\end{equation}
If $P$ has at least two rows, then the row $u$ of the equation $Px=r(P)x$ for the positive eigenvector $x$ shows that $r(P)>p_{uu}$. For
these facts see \cite[Chapter 2]{BP}.

\begin{lemma}\label{lem:walks}
Let $P$ be essentially nonnegative and $\operatorname{Re}z>r(P)$. Then
\begin{equation}\label{eq:walks}
  \bigl((zI-P)^{-1}\bigr)_{xy}=\sum_\omega w_z(\omega),\qquad
  w_z(\omega)=\prod_{l=1}^mp_{w_{l-1}w_l}\prod_{l=0}^m\frac1{z-p_{w_lw_l}},
\end{equation}
where $\omega=(w_0,\dots,w_m)$ runs through all walks without loops from $x$ to $y$ in the digraph of $P$. The series converges
absolutely, and for real $z$ all its terms are positive.
\end{lemma}

\begin{proof}
Let $P+cI\ge0$, and first let $z>r(P)$ be real. Then $(zI-P)^{-1}$ is the sum of the nonnegative matrices $(z+c)^{-k-1}(P+cI)^k$ over
$k\ge0$. We write the powers as sums over walks and collect the walks that become the same walk $\omega$ when we delete all their loops.
At the vertex $w_l$ the sum over the number $k$ of loops is $\sum_k(p_{w_lw_l}+c)^k(z+c)^{-k-1}=1/(z-p_{w_lw_l})$. This gives
\eqref{eq:walks} for real $z$. In general $|z-p_{uu}|\ge\operatorname{Re}z-p_{uu}>0$ for all $u$, so every term in \eqref{eq:walks} is
bounded by the same term for $\operatorname{Re}z$. Hence the series converges absolutely, and it is an analytic function of $z$ that
agrees with the rational function on the left side for real $z$.
\end{proof}

\begin{lemma}\label{lem:product}
Let $P$ be essentially nonnegative, let $z>r(P)$ be real, and let $G=(zI-P)^{-1}$. Then $G\ge0$, and
$G_{xs}G_{sy}\le G_{ss}G_{xy}$ for all $x,s,y$.
\end{lemma}

\begin{proof}
We use \eqref{eq:walks}. If we cut the walks from $x$ to $s$ at the first visit to $s$, we get $G_{xs}=FG_{ss}$, where $F$ is the sum of
$w_z(\omega)(z-p_{ss})$ over the walks $\omega$ from $x$ to $s$ that meet $s$ only at the end. In the same way the walks from $x$ to $y$
that pass through $s$ contribute $FG_{sy}$ to $G_{xy}$. Hence $G_{xs}G_{sy}=FG_{ss}G_{sy}\le G_{ss}G_{xy}$.
\end{proof}

\begin{lemma}\label{lem:perturbation}
Let $S$ be a sign pattern, and let $C$ be a real matrix of the same order in which every nonzero entry has the sign of the
corresponding entry of $S$. In each of the following two cases $S$ does not require eventual exponential nonnegativity.
\begin{enumerate}
\item[(a)] $C$ has a simple real eigenvalue $\lambda$, all other eigenvalues have smaller real part, and there are a right
eigenvector $x$ and a left eigenvector $y$ for $\lambda$ with $y^Tx>0$ and $x_ay_b<0$ for some $a$ and $b$.
\item[(b)] $C$ has a simple eigenvalue $\lambda$ that is not real, and all eigenvalues other than $\lambda$ and $\overline\lambda$ have
smaller real part.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B\in\QQ(S)$. Then $A_\varepsilon=C+\varepsilon B\in\QQ(S)$ for all $\varepsilon>0$. The eigenvalues depend continuously on the matrix, and
so do the spectral projections of simple eigenvalues. So for small $\varepsilon$ the matrix $A_\varepsilon$ has a simple eigenvalue
$\lambda_\varepsilon$ near $\lambda$ with a projection $\Pi_\varepsilon$ close to that of $\lambda$, and all eigenvalues other than
$\lambda_\varepsilon$ and $\overline{\lambda_\varepsilon}$ have smaller real part. In case (a) $\lambda_\varepsilon$ is real, and
$e^{-\lambda_\varepsilon\tau}e^{\tau A_\varepsilon}$ tends to $\Pi_\varepsilon$, which is close to $xy^T/(y^Tx)$. So the entry $(a,b)$ of
$e^{\tau A_\varepsilon}$ is negative for all large $\tau$. In case (b) let $\gamma\ne0$ be an entry of $\Pi_\varepsilon$. The corresponding
entry of $e^{\tau A_\varepsilon}$ is $2\operatorname{Re}(\gamma e^{\lambda_\varepsilon\tau})$ up to terms of smaller exponential order. It is
negative for arbitrarily large $\tau$, because $\lambda_\varepsilon$ is not real.
\end{proof}

\section{The conditions are sufficient}\label{sec:sufficient}

Let $S$ satisfy (i), (ii) and (iii), let $A\in\QQ(S)$, and let $i$ and $j$ be
vertices. We have to show that the entry $(i,j)$ of $e^{\tau A}$ is nonnegative for all large $\tau$. Let $H$ be the set of all
vertices on walks from $i$ to $j$. If $H$ is empty, the entry is $0$. Otherwise we can replace $A$ by $A[H]$. From now on all vertices are in
$H$, and all matrices have rows and columns in $H$. Note that $H$ contains the vertices of every walk that starts and ends in $H$. We write
$A[H]=P-N$, where $N\ge0$ has the entry $|a_{st}|$ at every negative arc $(s,t)$ with $s\ne t$ and zeros elsewhere. Then $P$ is essentially
nonnegative.

\smallskip
\emph{Step 1: the eigenvalues.} By (i) a negative arc $(s,t)$ with $s\ne t$ lies on no cycle. So it joins two different strong
components. We order the vertices such that every strong component $C$ is a set of consecutive vertices and all arcs between different
strong components go forward. Then $A[H]$ and $P$ are block triangular with the same diagonal blocks $P[C]$, and $N$ is strictly block
triangular. The digraph of $P[C]$ is strongly connected. So $r=r(P)$ is the largest of the numbers $r(P[C])$, and all eigenvalues of
$A[H]$ other than $r$ have real part less than $r$.

For real $z>r$ let $G(z)=(zI-P)^{-1}$ and $R(z)=(zI-A[H])^{-1}$. We have $zI-A[H]=zI-P+N=(zI-P)(I+GN)$, and $GN$ is strictly block
triangular and hence nilpotent. So
\begin{equation}\label{eq:series}
  R=(I+GN)^{-1}G=\sum_{k\ge0}(-1)^k(GN)^kG\qquad\text{(a finite sum).}
\end{equation}
We shall show that $R_{ij}(z)\to+\infty$ as $z$ decreases to $r$. By Lemma~\ref{lem:pole} this proves the theorem.

\smallskip
\emph{Step 2: $G_{ij}(z)\to+\infty$ as $z$ decreases to $r$.} Let $C$ be a strong component with $r(P[C])=r$, and let $u\in C$. There is a
walk from $i$ to $j$ through $u$. We replace each of its negative arcs $(s,t)$ with $s\ne t$ by an arc-positive walk from $s$ to $t$, which
exists by (iii), and delete all loops. The result is a walk without loops from $i$ through $u$ to $j$ in the digraph of $P$. Now we cut the
walks from $i$ to $j$ through $u$ at their first and at their last visit to $u$. As in the proof of Lemma~\ref{lem:product} this gives
$G_{ij}\ge FG_{uu}L$. Here $F$ and $L$ are sums of positive terms that do not increase with $z$. So for $r<z\le r+1$ they are at least as
large as for $z=r+1$. Since all closed walks through $u$ stay in $C$, we have $G_{uu}(z)=((zI-P[C])^{-1})_{uu}$, and this tends to $+\infty$ by
\eqref{eq:infinite}.

If $N=0$, then $R=G$, and we are done. So let $N\ne0$.

\smallskip
\emph{Step 3: the case $r>0$.} Let $k\ge1$. The entry $(i,j)$ of $(GN)^kG$ is the sum of the products
\[
  G_{is_1}\,|a_{s_1t_1}|\,G_{t_1s_2}\,|a_{s_2t_2}|\,G_{t_2s_3}\cdots|a_{s_kt_k}|\,G_{t_kj}
\]
over all sequences of $k$ negative arcs $(s_l,t_l)$ with $s_l\ne t_l$. Consider a product that is not $0$. By Lemma~\ref{lem:walks} each of
its factors $G_{xy}$ is a sum over walks from $x$ to $y$, and all these walks are parts of walks from $i$ to $j$ that contain a negative arc
other than a loop. By (ii) no vertex of such a walk has a positive loop or lies on a cycle of length at least $2$, since we could insert the
loop or the cycle into the walk. So the walks in the sum for $G_{xy}$ are paths, there are only finitely many of them, and each factor
$1/(z-p_{uu})$ in $w_z(\omega)$ is at most $1/r$ because $p_{uu}\le0$. Hence the entry $(i,j)$ of $(GN)^kG$ is bounded for $z>r$. By
\eqref{eq:series} the difference $R_{ij}-G_{ij}$ is bounded, and Step 2 gives $R_{ij}(z)\to+\infty$.

\smallskip
\emph{Step 4: the case $r\le0$.} Let $(s,t)$ be a negative arc with $s\ne t$. By (iii) there is an arc-positive walk $\omega$ from $s$ to
$t$ with an interior vertex $v$ that has no negative loop. Let $C$ be the strong component of $v$. Then $0\le p_{vv}\le r(P[C])\le r\le0$. So
$r=0=p_{vv}$, and $C=\{v\}$, since otherwise $p_{vv}<r(P[C])$. All diagonal entries of $P$ are at most $r=0$. So there are no positive loops, and
$\omega$ is a walk without loops. By (ii) the vertices $s$ and $t$ lie on no cycle. Hence $\{s\}$ and $\{t\}$ are strong components,
$G_{ss}=1/(z-p_{ss})$ and $G_{tt}=1/(z-p_{tt})$, and $\omega$ meets $s$ only at the start and $t$ only at the end. Thus $s$, $t$ and $v$ are three
different vertices of $\omega$. The term $w_z(\omega)$ in \eqref{eq:walks} contains the factors $G_{ss}$, $G_{tt}$ and $1/z$ that belong to them, and
for $0<z\le1$ all its other factors are bounded below by positive constants. So there is a $\kappa_{st}>0$ that does not depend on $z$ such that
\begin{equation}\label{eq:kappa}
  G_{st}(z)\ge w_z(\omega)\ge\frac{\kappa_{st}}z\,G_{ss}(z)\,G_{tt}(z)\qquad(0<z\le1).
\end{equation}
For all $x$ and $y$ Lemma~\ref{lem:product} gives $G_{xs}G_{st}G_{ty}\le G_{ss}G_{xt}G_{ty}\le G_{ss}G_{tt}G_{xy}\le\frac z{\kappa_{st}}G_{st}G_{xy}$.
We divide by $G_{st}>0$ and get
\begin{equation}\label{eq:gng}
  G_{xs}\,G_{ty}\le\frac z{\kappa_{st}}\,G_{xy}.
\end{equation}
Now we multiply by $|a_{st}|$ and add over all negative arcs $(s,t)$ with $s\ne t$. This gives $GNG\le\delta G$ with
$\delta=\delta(z)=z\sum_{(s,t)}|a_{st}|/\kappa_{st}$, and by induction $(GN)^kG\le\delta^kG$ for all $k$. If $z$ is so small that
$\delta\le\frac13$, then \eqref{eq:series} gives $R_{ij}\ge(1-\delta-\delta^2-\cdots)G_{ij}\ge\frac12G_{ij}$. So $R_{ij}(z)\to+\infty$ by
Step 2. This completes the proof of Theorem~\ref{thm:sufficient}.

\section{Patterns with a mixed pair}\label{sec:examples}

\begin{theorem}\label{thm:family}
Let $S$ be a sign pattern of order $n\ge3$ with two different vertices $s$ and $t$ such that the following holds.
\begin{enumerate}
\item[(a)] The arc $(s,t)$ is negative, all other arcs except loops are positive, and $s$ and $t$ have no positive loops.
\item[(b)] Without the arc $(s,t)$ the digraph $\Gamma(S)$ is still strongly connected. It contains the arc $(t,s)$. Apart from loops this is the
only arc that ends in $s$ and the only arc that starts in $t$.
\item[(c)] Every path of length at least $2$ from $s$ to $t$ has an interior vertex without negative loop.
\end{enumerate}
Then $S$ requires eventual exponential positivity, and it satisfies neither \textup{(i)} nor \textup{(ii)}.
\end{theorem}

For the pattern in Theorem~\ref{thm:examples} we take $s=1$ and $t=n$. Then $1,2,\dots,n$ is the only path of length at least $2$ from $s$ to
$t$. So Theorem~\ref{thm:examples} follows. The first eight patterns in \eqref{eq:ten} are also of this form.

\begin{proof}
The walk $s,t,s$ violates (i) and (ii). Let $A\in\QQ(S)$. We put $s$ first and $t$ last. Then
\[
  A=\begin{pmatrix}-p&u^T&-c\\0&M&v\\b&0&-q\end{pmatrix}
\]
with $b,c>0$, $p,q\ge0$, nonnegative vectors $u,v$ and an essentially nonnegative matrix $M=(m_{xy})$ of order $n-2$. By (b) a path from $s$ to a
vertex of $M$ does not meet $t$, and a path from a vertex of $M$ to $t$ does not meet $s$. So every vertex of $M$ lies on a walk from $s$ to $t$
whose interior vertices belong to $M$. In particular, there is a path of length at least $2$ from $s$ to $t$. By (c) some $m_{xx}$ is
nonnegative, and so $r=r(M)\ge0$. For $\operatorname{Re}z>r$ let $g(z)=u^T(zI-M)^{-1}v$. By Lemma~\ref{lem:walks}
\begin{equation}\label{eq:g}
  g(z)=\sum_{(w_1,\dots,w_k)}\frac{u_{w_1}m_{w_1w_2}\cdots m_{w_{k-1}w_k}v_{w_k}}{(z-m_{w_1w_1})\cdots(z-m_{w_kw_k})},
\end{equation}
where the sum is over all $(w_1,\dots,w_k)$, $k\ge1$, for which $s,w_1,\dots,w_k,t$ is a walk without loops in $\Gamma(S)$. If we cut out the closed
parts of such a walk, we get a path of length at least $2$ from $s$ to $t$. So by (c) at least one of the vertices $w_1,\dots,w_k$ has no negative loop.

\smallskip
\emph{Step 1: the eigenvalue $h$.} Let $Q(z)=(z+p)(z+q)+bc$. The Schur complement of $zI-M$ in $zI-A$ gives
\begin{equation}\label{eq:schur}
  \det(zI-A)=\det(zI-M)\,\bigl(Q(z)-b\,g(z)\bigr).
\end{equation}
On the interval $(r,\infty)$ the function $g$ is strictly decreasing and tends to $0$ at infinity, and as in Step 2 of
Section~\ref{sec:sufficient} we see that it tends to $+\infty$ as $z$ decreases to $r$. The function $Q$ is positive and strictly increasing on
this interval, since $r\ge0$. So there is exactly one $h>r$ with $Q(h)=b\,g(h)$, and $h$ is a simple zero of \eqref{eq:schur} because
$Q'(h)-b\,g'(h)>0$. Let $x$ be the vector with the parts $h+q$, $b\,(hI-M)^{-1}v$, $b$, and let $y$ be the vector with the parts $b$,
$b\,(hI-M^T)^{-1}u$, $h+p$. Then $Ax=hx$ and $y^TA=hy^T$. For the first row and for the last column this is the equation $Q(h)=b\,g(h)$, and for the
others it is clear. All entries of $x$ and $y$ are positive by Lemma~\ref{lem:walks}, because every vertex of $M$ can be reached from $s$ and leads to
$t$ inside of $M$.

\smallskip
\emph{Step 2: all other eigenvalues have real part less than $h$.} Let $z=\xi+i\eta$ be an eigenvalue of $A$ with $\xi\ge h$. Then
$Q(z)=b\,g(z)$ by \eqref{eq:schur}, since $\xi>r$. We claim that
\begin{equation}\label{eq:upper}
  |z\,g(z)|\le\xi\,g(\xi)\le h\,g(h).
\end{equation}
Consider a term of \eqref{eq:g}, and let $l\ge0$ be the diagonal entry of $M$ for one of its vertices without negative loop. Then $0\le l\le r<\xi$ and
$\xi^2|z-l|^2-(\xi-l)^2|z|^2=\eta^2(\xi^2-(\xi-l)^2)\ge0$. So $|z/(z-l)|\le\xi/(\xi-l)$. For the other factors we use $|z-m_{xx}|\ge\xi-m_{xx}$. By
adding all terms we get the first inequality in \eqref{eq:upper}. The second one holds because $\xi/(\xi-l)$ and all $1/(\xi-m_{xx})$ do not
increase with $\xi$.

Now we write $Q(z)=z^2+\alpha z+\beta$ with $\alpha=p+q\ge0$ and $\beta=pq+bc>0$. A direct computation gives
\begin{equation}\label{eq:squares}
\begin{aligned}
  |z\,Q(z)|^2-\bigl(\xi\,Q(\xi)\bigr)^2=\eta^2\Bigl[&(\xi^2+\alpha\xi)^2+2\alpha\beta\xi+(\eta^2-\beta)^2\\
  &+(3\xi^2+2\alpha\xi+\alpha^2)\eta^2+\xi^2(2\xi^2+2\alpha\xi+\alpha^2)\Bigr].
\end{aligned}
\end{equation}
The bracket is positive. So $|z\,Q(z)|\ge\xi\,Q(\xi)$, with equality only for $\eta=0$. Since $\xi\,Q(\xi)$ is strictly increasing for $\xi>0$, we
get
\[
  b\,h\,g(h)\ge b\,|z\,g(z)|=|z\,Q(z)|\ge\xi\,Q(\xi)\ge h\,Q(h)=b\,h\,g(h).
\]
So equality holds everywhere, which means that $\eta=0$ and $\xi=h$, that is, $z=h$. As in Section~\ref{sec:example} it follows that $A$ is EEP.
\end{proof}

\begin{proposition}\label{prop:two}
The last two patterns in \eqref{eq:ten}, which have two negative entries outside the diagonal, require eventual exponential positivity.
\end{proposition}

\begin{proof}
Let $a,b,c,d,e>0$, $l\ge0$ and
\[
  A=\begin{pmatrix}0&a&0\\-b&-l&c\\d&-e&0\end{pmatrix}.
\]
The characteristic polynomial $f(z)=z^3+lz^2+(ab+ce)z-acd$ is strictly increasing for $z\ge0$, and $f(0)<0$. So it has exactly one positive zero $h$,
and this zero is simple. The other two zeros have the negative sum $-l-h$ and the positive product $acd/h$. So they are both negative, or they are
complex conjugates with negative real part. By $f(h)=0$ the vectors $x=(ah,\,h^2,\,ad-eh)^T$ and $y=(cd-bh,\,h^2,\,ch)^T$ satisfy $Ax=hx$ and
$y^TA=hy^T$. From $f(ad/e)>(ab+ce)\frac{ad}e-acd>0$ and $f(cd/b)>(ab+ce)\frac{cd}b-acd>0$ we see that $h<ad/e$ and $h<cd/b$. So $x$ and $y$ are
positive, and $A$ is EEP as in Section~\ref{sec:example}.
\end{proof}

\section{Necessary conditions}\label{sec:necessary}

\begin{lemma}\label{lem:necessary}
Let $S$ be a sign pattern that requires eventual exponential nonnegativity.
\begin{enumerate}
\item[(a)] Every cycle of length at least $2$ in $\Gamma(S)$ is arc-positive or is a mixed pair.
\item[(b)] Let $(s,t)$ be a negative arc with $s\ne t$, and let $Z$ be a positive loop or an arc-positive cycle. If $Z$ does not contain $s$, then
every walk from $t$ to a vertex of $Z$ passes through $s$. If $Z$ does not contain $t$, then every walk from a vertex of $Z$ to $s$ passes
through $t$.
\item[(c)] If $s$ and $t$ are a mixed pair, then there is a vertex other than $s$ and $t$ that has no negative loop.
\item[(d)] If $S_{st}=-$ and $S_{ts}=+$, then there is an arc-positive path of length at least $2$ from $s$ to $t$, and the arc $(t,s)$ is the only
path from $t$ to $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $n$ be the order of $S$. In (a), (b) and (c) we assume that the statement is false and find a matrix $C$ as in Lemma~\ref{lem:perturbation}.

(a) Let $W$ be a cycle of length $k\ge2$ that has a negative arc and is not a mixed pair. Let $C$ have the entries $\pm1$, with the signs of $S$, at the
arcs of $W$ and zeros elsewhere. Its characteristic polynomial is $z^{n-k}(z^k-1)$ if the number of negative arcs of $W$ is even, and $z^{n-k}(z^k+1)$ if it
is odd. In the first case $1$ is a simple eigenvalue, and all others have smaller real part. There is a right eigenvector $x$ for $1$ that is $0$ outside of
$W$ and has entries $\pm1$ on $W$, with $x_a=c_{ab}x_b$ for every arc $(a,b)$ of $W$. Then also $x_b=c_{ab}x_a$, so $y=x$ is a left eigenvector. We have
$y^Tx=k$, and $x_ay_b=c_{ab}=-1$ if $(a,b)$ is a negative arc of $W$. This is case (a) of Lemma~\ref{lem:perturbation}. In the second case $k\ge3$, since $W$ is
not a mixed pair. The eigenvalue $\lambda=e^{\pi i/k}$ is simple and not real with real part $\cos(\pi/k)>0$, and all eigenvalues other than $\lambda$ and
$\overline\lambda$ have smaller real part. This is case (b) of Lemma~\ref{lem:perturbation}.

(b) By symmetry it is enough to prove the first statement. Suppose that $s$ is not in $Z$ and that some walk from $t$ to a vertex of $Z$ does not pass
through $s$. A shortest walk of this kind is a path $\pi$, and only its last vertex is in $Z$. Let $C$ have the entries $\pm1$, with the signs of $S$, at the
arc $(s,t)$, at the arcs of $\pi$ and at the arcs of $Z$, and zeros elsewhere. Then $Z$ is the only cycle or loop in the digraph of $C$. So the characteristic
polynomial of $C$ is $z^{n-k}(z^k-1)$, where $k$ is the number of vertices of $Z$, and again $1$ is a simple eigenvalue, and all others have smaller real part.
Let $y$ be $1$ on $Z$ and $0$ elsewhere. This is a left eigenvector for $1$, because no arc of $C$ leaves $Z$. Let $x$ be the right eigenvector that is $1$ on
$Z$. If we go back from $Z$ along $\pi$ to $t$ and then to $s$, the entry of $x$ changes its sign at every negative arc, and $(s,t)$ is negative. So $x_a=-1$
for some $a$. Then $x_ay_b=-1$ for every vertex $b$ of $Z$, and $y^Tx=k$. This is case (a) of Lemma~\ref{lem:perturbation}.

(c) Suppose that all vertices other than $s$ and $t$, if there are any, have negative loops. Let $C$ have the entries $c_{st}=\pm3$ and $c_{ts}=\mp3$ and
$c_{ss},c_{tt}\in\{-1,0,1\}$ with the signs of $S$, the entries $c_{vv}=-3$ for all other vertices $v$, and zeros elsewhere. The eigenvalues of $C$ are $-3$,
with multiplicity $n-2$, and the two zeros of $(z-c_{ss})(z-c_{tt})+9$. These two are not real, and their real part is $\frac12(c_{ss}+c_{tt})\ge-1$. This is
case (b) of Lemma~\ref{lem:perturbation}.

(d) By (a) the negative arc $(s,t)$ lies on no cycle of length at least $3$. So the arc $(t,s)$ is the only path from $t$ to $s$. A path of length at least $2$
from $s$ to $t$ forms a cycle with the arc $(t,s)$, and by (a) this cycle is arc-positive. So it is enough to show that there is such a path. Suppose that there
is none. Let $A\in\QQ(S)$, and let $A'$ be the matrix that arises from $A$ if $a_{st}$ and $a_{ts}$ are replaced by $0$. In its digraph there are no walks between
$s$ and $t$. So the entries $(s,t)$ and $(t,s)$ of $G=(zI-A')^{-1}$ are $0$. Let $R=(zI-A)^{-1}$. The equation $R=G+G(A-A')R$ gives
$R_{st}=G_{ss}a_{st}R_{tt}$ and $R_{tt}=G_{tt}+G_{tt}a_{ts}R_{st}$. Hence $R_{st}=a_{st}\gamma/(1-a_{st}a_{ts}\gamma)$ with $\gamma=G_{ss}G_{tt}$, and in the same way
$R_{ts}=a_{ts}\gamma/(1-a_{st}a_{ts}\gamma)$. So $a_{ts}R_{st}=a_{st}R_{ts}$, and therefore $a_{ts}(e^{\tau A})_{st}=a_{st}(e^{\tau A})_{ts}$ for all $\tau$. Now
let $A$ be EEN. Since $a_{st}<0<a_{ts}$, both entries of $e^{\tau A}$ must be $0$ for all large $\tau$. But the entry $(s,t)$ is an analytic function of $\tau$ with
the derivative $a_{st}\ne0$ at $\tau=0$. So no matrix in $\QQ(S)$ is EEN, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:necessary}]
(i$'$) is Lemma~\ref{lem:necessary}(a).

(ii$'$) Let $(s,t)$ be a negative arc with $s\ne t$ that belongs to no mixed pair. By Lemma~\ref{lem:necessary}(a) it lies on no cycle, so there is no walk from
$t$ to $s$. Suppose that a walk contains $(s,t)$ and also $Z$, where $Z$ is a positive loop or a cycle of length at least $2$. Then there is a walk from $t$ to a
vertex of $Z$ or from a vertex of $Z$ to $s$. By symmetry it is enough to consider the first case. If $Z$ is a mixed pair, then by Lemma~\ref{lem:necessary}(d) its
two vertices lie on an arc-positive cycle, and we replace $Z$ by this cycle. So by Lemma~\ref{lem:necessary}(a) we may assume that $Z$ is a positive loop or an
arc-positive cycle. Since there is no walk from $t$ to $s$, the vertex $s$ is not in $Z$, and our walk from $t$ to $Z$ does not pass through $s$. This contradicts
Lemma~\ref{lem:necessary}(b). In particular, $s$ and $t$ have no positive loops and lie on no cycles.

(iii) We first show that for every negative arc $(s,t)$ with $s\ne t$ there is an arc-positive walk from $s$ to $t$. For arcs of mixed pairs this is
Lemma~\ref{lem:necessary}(d). Let $(s,t)$ belong to no mixed pair. We have just seen that $s$ and $t$ lie on no cycles. Let $H(s,t)$ be the set of all vertices on
walks from $s$ to $t$. We use induction on the number of its elements. If $H(s,t)=\{s,t\}$, then a walk from $s$ to $t$ consists of loops at $s$, the arc $(s,t)$ and
loops at $t$, and so $(e^{\tau A})_{st}=a_{st}\int_0^\tau e^{a_{ss}\sigma}e^{a_{tt}(\tau-\sigma)}\,d\sigma<0$ for all $A\in\QQ(S)$ and $\tau>0$, a contradiction.
Otherwise there is a walk $\omega$ without loops from $s$ to $t$ that passes through another vertex. It meets $s$ only at the start and $t$ only at the end. So it does
not use the arc $(s,t)$. Let $(s',t')$ be a negative arc of $\omega$ that belongs to no mixed pair. The set $H(s',t')$ is contained in $H(s,t)$. It does not contain $s$
if $s'\ne s$, and it does not contain $t$ if $t'\ne t$, because $s$ and $t$ lie on no cycles. So it is smaller than $H(s,t)$, and by the induction hypothesis there is
an arc-positive walk from $s'$ to $t'$. Hence we can replace all negative arcs of $\omega$ by arc-positive walks, and the claim is proved.

Now suppose that (iii) fails for $(s,t)$. Then every interior vertex $u$ of a walk $\omega$ without loops from $s$ to $t$ has a negative loop, because we can replace the
negative arcs of $\omega$ by arc-positive walks, and $u$ is still an interior vertex. First let $s$ and $t$ be a mixed pair, and let $C$ be their strong component. Since $C$
has more than one vertex, every vertex of $C$ is an interior vertex of a walk without loops from $s$ to $t$. So all vertices of $C$ have negative loops. But $S[C]$ requires
eventual exponential nonnegativity, and this contradicts Lemma~\ref{lem:necessary}(c).

Now suppose that $(s,t)$ belongs to no mixed pair. Then all vertices in $J=H(s,t)\setminus\{s,t\}$ have negative loops, and $s$ and $t$ have no positive loops and lie on
no cycles. Let $n$ be the order of $S$. We choose a matrix $A\in\QQ(S)$ with $a_{uu}=-n$ for $u\in J$, with $a_{ss},a_{tt}\in\{0,-1\}$ and $a_{st}=-K$, and with all
other entries in $\{-1,0,1\}$. By Gershgorin's theorem all eigenvalues of $A[J]$ have real part at most $-n+(n-3)=-3$. Since $s$ and $t$ lie on no cycles, $A[H(s,t)]$ is
block triangular with the diagonal blocks $a_{ss}$, $A[J]$ and $a_{tt}$, and
\[
  \bigl((zI-A)^{-1}\bigr)_{st}=\frac{g(z)-K}{(z-a_{ss})(z-a_{tt})},\qquad g(z)=\sum_{u,v\in J}a_{su}\bigl((zI-A[J])^{-1}\bigr)_{uv}a_{vt} .
\]
The function $g$ does not depend on $K$, and all its poles have real part at most $-3$. Let $r$ be the larger one of $a_{ss}$ and $a_{tt}$, and choose
$K>g(r)$. Then the function above tends to $-\infty$ as $z$ decreases to $r$, and all its poles other than $r$ have real part less than $r$. By
Lemma~\ref{lem:pole} the entry $(s,t)$ of $e^{\tau A}$ is negative for all large $\tau$. This is a contradiction, and (iii) is proved.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:eep}]
Clearly (3) implies (1). For a reducible matrix $A$ of order $n\ge2$ some entry of $e^{\tau A}$ is $0$ for all $\tau$. So (1) implies (4). Let (4) hold. Then $S$
satisfies (i) by Corollary~\ref{cor:conjecture}. Since $\Gamma(S)$ is strongly connected, every arc that is not a loop lies on a cycle of length at least $2$. So
all these arcs are positive, and (2) holds. Finally let (2) hold and $A\in\QQ(S)$. Then $A+cI\ge0$ for some $c>0$, and for all $i$ and $j$ there is a $k$ with
$((A+cI)^k)_{ij}>0$. So all entries of $e^{\tau A}=e^{-c\tau}e^{\tau(A+cI)}$ are positive for every $\tau>0$, and (3) holds.
\end{proof}

\section{Small orders and the number of negative entries}\label{sec:small}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
For patterns without mixed pairs we use Corollary~\ref{cor:conjecture}. A pattern with a mixed pair does not satisfy (i). By Lemma~\ref{lem:necessary}(c) it does not
require eventual exponential nonnegativity if its order is $2$. This proves the first statement. The ten patterns in \eqref{eq:ten} require eventual exponential
positivity by Theorem~\ref{thm:family} and Proposition~\ref{prop:two}. It remains to show that every pattern $S$ of order $3$ with a mixed pair that requires eventual
exponential nonnegativity arises from one of them. Let $S_{st}=-$ and $S_{ts}=+$, and let $v$ be the third vertex. By Lemma~\ref{lem:necessary}(d) we have
$S_{sv}=S_{vt}=+$, and at least one of $S_{tv}$ and $S_{vs}$ is $0$. By Lemma~\ref{lem:necessary}(c) the vertex $v$ has no negative loop. By
Lemma~\ref{lem:necessary}(b), applied to walks of length $0$, the vertices $s$ and $t$ have no positive loops. If $S_{tv}=S_{vs}=0$, then $S$ with the indices in the
order $s,v,t$ is one of the first eight patterns in \eqref{eq:ten}.

Let $S_{tv}\ne0$ and $S_{vs}=0$. If $S_{tv}=+$, then $t,v,t$ is an arc-positive cycle that does not contain $s$, a contradiction to
Lemma~\ref{lem:necessary}(b). So $S_{tv}=-$, and $t$ and $v$ are a mixed pair, too. By Lemma~\ref{lem:necessary}(c) for this pair $s$ has no negative loop,
and by Lemma~\ref{lem:necessary}(b) for the negative arc $(t,v)$ the vertex $v$ has no positive loop. So $S_{ss}=S_{vv}=0$, and $S$ with the indices in the
order $v,t,s$ is one of the last two patterns in \eqref{eq:ten}. Finally let $S_{tv}=0$ and $S_{vs}\ne0$. Then the same argument applies to $S^T$ with $s$ and $t$
exchanged. The last two patterns in \eqref{eq:ten} do not change if we transpose them and exchange the indices $1$ and $3$. So $S$ arises from one of them as well.
\end{proof}

\begin{proposition}\label{prop:count}
A sign pattern of order $n\ge2$ that requires eventual exponential nonnegativity has at most $\frac{(n-1)(n-2)}2+2$ negative entries.
\end{proposition}

\begin{proof}
Let $S$ be such a pattern. First suppose that $S$ has no mixed pair. Then (i), (ii) and (iii) hold, and we argue as in \cite{E}. We number the vertices such that
every strong component consists of consecutive numbers and all arcs between different strong components go from smaller to larger numbers. Let $(i,j)$ be a negative arc
with $i\ne j$. By (ii) $\{i\}$ and $\{j\}$ are strong components, and by (iii) there is a vertex $v$ without negative loop on a walk from $i$ to $j$ that is different from
$i$ and $j$. So $i<v<j$. Hence $j\ge i+2$, and if $j=i+2$, then the vertex $i+1$ has no negative loop. Let $q$ be the number of negative arcs $(i,i+2)$. Among the
$\frac{(n-1)(n-2)}2$ pairs $(i,j)$ with $j\ge i+2$ there are $n-2$ with $j=i+2$. So at most $\frac{(n-1)(n-2)}2-(n-2)+q$ arcs other than loops and at most $n-q$ loops are
negative. The sum of these two numbers is $\frac{(n-1)(n-2)}2+2$.

Now let $S$ have a mixed pair. Let $C$ be a strong component with $c$ vertices that contains a mixed pair. We claim that $S[C]$ has at most $2c-3$ negative entries. By
(i$'$) every negative arc in $C$ that is not a loop belongs to a mixed pair. We regard the mixed pairs in $C$ as the edges of a graph on $C$. This graph has no cycle.
Otherwise we could walk around the cycle in both directions, and a mixed pair on it with $S_{st}=-$ and $S_{ts}=+$ would have a path of length at least $2$ from $t$ to $s$, in
contrast to Lemma~\ref{lem:necessary}(d). Hence $j\ge1$ vertices of $C$ contain at most $j-1$ mixed pairs. Let $U$ be the set of the vertices in $C$ without negative loop. By
Lemma~\ref{lem:necessary}(c) for $S[C]$ the set $U$ is not contained in any mixed pair. If $U$ has only one element, then this element belongs to no mixed pair, and there are
at most $c-2$ mixed pairs and $c-1$ negative loops. If $U$ has at least two elements, there are at most $c-1$ mixed pairs and $c-2$ negative loops. This proves the claim, and it
also shows that $c\ge3$.

A strong component with $c\ge2$ vertices and without mixed pair has at most $c\le2c-2$ negative entries, because by (i$'$) all its arcs except loops are positive. Let $k$ be
the number of strong components that have only one vertex, and let $m=n-k\ge3$. By (i$'$) and (ii$'$) a negative arc that joins two different strong components joins two of
these $k$ vertices, and at most one arc joins any two of them. So $S$ has at most $\frac{k(k-1)}2+k+(2m-3)$ negative entries, and
\[
  \frac{(n-1)(n-2)}2+2-\frac{k(k+1)}2-(2m-3)=k(m-2)+\frac{(m-3)(m-4)}2\ge0 . \qedhere
\]
\end{proof}

\section{Programs}\label{sec:programs}

Two programs in Python accompany this paper as ancillary files. The proofs do not use them. The program \file{verify.py} decides exactly, with Sturm chains for the poles of the
Laplace transform, which sign every entry of $e^{\tau A}$ has for large $\tau$ if $A$ has integer entries. It checks Theorem~\ref{thm:small} for all sign patterns of order at
most $3$. For each of the $17847$ patterns of order $3$ that do not require eventual exponential nonnegativity it has a matrix that is not EEN, with the entries $0$, $1$, $-1$ or
from the file \file{witnesses.json}. It also tests Theorems~\ref{thm:sufficient} and~\ref{thm:family} and the matrices in the proofs of Section~\ref{sec:necessary} for random
patterns of order up to $6$. The program \file{second\_check.py} shares no code with it. It computes $e^{\tau A}$ with interval arithmetic for $\tau=2^k$ up to $2^{40}$, repeats the
tests of Theorems~\ref{thm:sufficient}, \ref{thm:small} and~\ref{thm:family}, and checks Lemma~\ref{lem:product}, the identity in the proof of Lemma~\ref{lem:necessary}(d) and the
formulas \eqref{eq:gng}, \eqref{eq:schur} and \eqref{eq:squares} at random points.

\section{Questions}\label{sec:questions}

\begin{question}\label{q:mixed}
Which sign patterns with mixed pairs require eventual exponential nonnegativity? Does an irreducible pattern of order at least $2$ that requires it always require eventual
exponential positivity as well?
\end{question}

For order $3$ Theorem~\ref{thm:small} answers both questions, and for patterns without mixed pairs Corollary~\ref{cor:eep} answers the second one with yes. In general
Theorem~\ref{thm:necessary} and Lemma~\ref{lem:necessary} give necessary conditions. They are not sufficient, because the pattern of order $5$ in Section~\ref{sec:related}
satisfies all of them.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}